\documentclass[aps,prl,reprint,10pt,superscriptaddress,amsmath,amssymb,floatfix]{revtex4-2}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{graphicx}
\usepackage{mathtools}
\usepackage{amsthm}
\usepackage[hypertexnames=false,bookmarksnumbered=true,
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue,
  pdftitle={Exact Saturation Threshold for Scalar Increments in the Three-Dimensional Kraichnan Model},
  pdfauthor={Jiaxu Wen}
]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\theoremstyle{remark}

\newcommand{\R}{\mathbb{R}}

\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\HS}{\mathrm{HS}}

\newcommand{\diss}{\mathrm{diss}}
\newcommand{\sh}{\mathrm{sh}}
\newcommand{\orig}{\mathrm{orig}}
\newcommand{\rem}{\mathrm{rem}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\ind}{\mathbf{1}}

\begin{document}

\title{Exact Saturation Threshold for Scalar Increments\texorpdfstring{\\}{ }in the Three-Dimensional Kraichnan Model}

\author{Jiaxu Wen}
\email{wenjiaxu@mail.ustc.edu.cn}
\affiliation{Laboratory of Spin Magnetic Resonance, School of Physical Sciences, Anhui Province Key Laboratory of Scientific Instrument Development and Application, University of Science and Technology of China, Hefei 230026, China}
\affiliation{Hefei National Research Center for Physical Sciences at the Microscale, University of Science and Technology of China, Hefei 230026, China}

\date{Zenodo v1.0.0, 31 December 2026}

\begin{abstract}
What determines whether a passive scalar retains a contrast across arbitrarily many inertial scales? In the forced three-dimensional incompressible Kraichnan model, we prove that the structure-function exponents $\zeta_p$ saturate if and only if the velocity roughness exponent $0<\xi<2$ exceeds one. We first reach stationarity, remove the infrared cutoff and then molecular diffusion, and extract each exponent at vanishing separation before increasing the even order $p$. We obtain $\zeta_p\asymp_\xi(\log p)^{1-\xi}$ for $0<\xi<1$ and $\zeta_p\asymp(\log\log p)^{3/2}$ at $\xi=1$. Just above the threshold, $\zeta_p(1+\epsilon)\asymp[\min\{\log\log p,1/\epsilon\}]^{3/2}$ uniformly for small $\epsilon>0$ and large even $p$. An attained variational formula balances the probability cost of a transport history against its loss of signed tracer mass. In the saturated regime the ceiling $M$ is also the probability exponent of a resolved step across adjacent half-balls. Such fronts occur even on an open interval where $M>3$ and the scalar has a locally H\"older continuous modification. We obtain the fixed-jump cost in the divergent regimes and an exact dissipation response averaged over a shell of separations. At fixed positive separation the moments grow faster than Gaussian moments and the negative logarithmic density derivative is sublinear in the contrast.
\end{abstract}

\maketitle

\section{Surviving scalar contrast}
\label{sec:intro}

Two tracers released from the same point can separate in a rough velocity field. By itself, however, spontaneous trajectory dispersion says little about the persistence of a scalar difference: two draws from the \emph{same} conditional tracer distribution can separate even when the difference of the distributions is zero. A scalar increment compares two distinct distributions transported backward in time by a \emph{common} velocity realization. Can these distributions remain distinct across arbitrarily many scales at a finite probability cost per scale? The answer determines both the high-order spectrum and the probability of a visible front.

\subsection{Model and order of limits}
\label{subsec:model}

The passive scalar $\theta(t,x)$ in $\R^3$ obeys the Stratonovich equation with velocity spectrum specified below:
\begin{align}
\partial_t \theta + u\cdot\nabla\theta &= \kappa \Delta \theta + f, \label{eq:spde}\\
\widehat{D}_{m,ij}(k) &= D_0(|k|^2+m^2)^{-(3+\xi)/2}(\delta_{ij}-\hat{k}_i\hat{k}_j). \label{eq:Dhat}
\end{align}
We use inverse Fourier measure $d^3k/(2\pi)^3$ and forcing covariance $C_L(x) = C(x/L)$. The incompressible velocity $u$ and source $f$ are independent, spatially homogeneous, centered Gaussian fields white in time; the temporal $\delta(t-t')$ factor is omitted in~\eqref{eq:Dhat} and $C_L$. Throughout, $0<\xi<2$, $\gamma = 2-\xi$, and $D_0, L > 0$. The source profile $C:\R^3\to\R$ is radial, smooth, rapidly decreasing, and positive definite, normalized by $C(0)=1$.

Starting from $\theta(0,\cdot)=0$ (and removing any ultraviolet velocity cutoff at fixed $m,\kappa>0$ when regularizing), we pass first to the stationary state, then remove the infrared mass $m\downarrow 0$, and then remove molecular diffusivity $\kappa\downarrow 0$. Let $A>0$ be the limiting longitudinal coefficient of $D_m(0)-D_m(x)$. Measuring length in units of $L$, time in units of $L^\gamma/A$, and scalar amplitude in units of $(L^\gamma/A)^{1/2}$, the physical baseline is $Ls$ and the dimensionless increment along a unit vector $e\in\R^3$ is
\begin{equation}
Y_s=\theta(x+se)-\theta(x),\quad X_s=|Y_s|,\quad S_p(s)=\E X_s^p.
\label{eq:obs}
\end{equation}
Structure-function exponents $\zeta_p$ are extracted by taking $s\downarrow 0$ at each fixed even order $p=2n\ge 2$, and only afterward examining the large-order limit $p\to\infty$. We use the full total-variation (TV) norm $\|\mu\|_{\TV}=|\mu|(\R^3)$, twice the probability distance for a difference of probabilities.

\subsection{What the fixed-order theorem leaves open}
\label{subsec:input}

For each fixed even $p$, we use Theorem~1 of Ref.~\cite{Wen2026Fixed}, Eqs.~(B1)--(B3) and (S1), with its Supplemental Material, Secs.~S1--S4. In the units above the fixed-order result gives $\zeta_2=\gamma$ and
\begin{equation}
S_p(s) = s^{\zeta_p}\bigl[K_p + O(s^{\omega_p})\bigr],\qquad K_p,\omega_p>0,
\label{eq:fixedorder}
\end{equation}
as $s\downarrow0$, with $S_0=1$, $\zeta_0=0$. The second-order amplitude $K_2=2/(3\gamma)$ follows directly from the pair potential. The exponents are independent of the source profile and obey, for $p=2,4,\ldots$,
\begin{equation}
2\zeta_p > \zeta_{p-2} + \zeta_{p+2},\qquad \zeta_{p+2} > \zeta_p.
\label{eq:concavity}
\end{equation}
Hence $\zeta_p<p\gamma/2$ for $p>2$. The constants and onset in~\eqref{eq:fixedorder} can depend on $p$. The successive increments $\zeta_{p+2}-\zeta_p$ are strictly positive and decreasing. Are they summable?

We answer this question by identifying the exponent at each order with an attained minimum over histories of a single signed tracer distribution. This replaces the order-dependent particle spectrum by a common transport problem. We bound its cost from both sides and show how it can be observed in the scalar field. Complete proofs are given in the Supplemental Material (SM)~\cite{SM}.

\subsection{Saturation and fronts}
\label{subsec:mainthms}

Let $M = M(\xi) = \sup_{p\text{ even}}\zeta_p(\xi)\in(0,\infty]$. By~\eqref{eq:concavity}, $\zeta_p\uparrow M$ as $p\to\infty$ through even integers.

\begin{theorem}[Phase diagram and uniform crossover]
\label{thm:phase}
In the stated order of limits,
\begin{align}
0<\xi<1 &: \quad \zeta_p \asymp_\xi (\log p)^{1-\xi}, \nonumber\\
\xi = 1 &: \quad \zeta_p \asymp (\log\log p)^{3/2}, \label{eq:phase}\\
1<\xi<2 &: \quad \zeta_p \uparrow M(\xi) < \infty. \nonumber
\end{align}
Moreover, there exists $\epsilon_0>0$ such that for $\xi = 1+\epsilon$ with $0<\epsilon\le\epsilon_0$ and sufficiently large even $p$, uniformly in $(\epsilon,p)$,
\begin{equation}
\zeta_p(1+\epsilon) \asymp \bigl[\min\{\log\log p,\,1/\epsilon\}\bigr]^{3/2}.
\label{eq:crossover}
\end{equation}
In particular, on the saturated side $M(1+\epsilon) \asymp \epsilon^{-3/2}$ as $\epsilon\downarrow 0$.
\end{theorem}

Here $a\asymp b$ means that $a/b$ is bounded above and below by positive constants. The comparison scale changes regime at $\log\log p$ of order $1/\epsilon$. This concerns the order dependence after the spatial limit, distinct from the distance at which a fixed-order fit stabilizes.

Fix $0<l<u<\infty$, a value tolerance $\delta>0$ and a volume tolerance $0<\eta<1/2$. Define two signed events:
\begin{itemize}
\item $G_s(a)$: $l < Y_s < u$, and in each ball of radius $as$ centered at $x$ or $x+se$, at most volume fraction $\eta$ of points differ in scalar value from that endpoint by more than $\delta$.
\item $H_s(J)$: $l<Y_s<u$, with the same requirements in the two halves of the ball of radius $Js$ centered at the midpoint and cut by the plane normal to $e$.
\end{itemize}

\begin{theorem}[Fronts and fixed jumps]
\label{thm:fronts}
For every fixed $t>0$,
\begin{equation}
\lim_{s\downarrow 0}\frac{-\log \Prob(X_s>t)}{\log(1/s)} = M(\xi) \in (0,\infty].
\label{eq:fixedjump-exp}
\end{equation}
When $M<\infty$, for the prescribed tolerances there exists $0<a<1/4$ such that, for every fixed finite $J\ge1$,
\begin{equation}
\Prob(G_s(a))=s^{M+o(1)},\quad \Prob(H_s(J))=s^{M+o(1)}
\label{eq:front-prob}
\end{equation}
as $s\downarrow 0$. In particular, since $M(1+\epsilon)\asymp \epsilon^{-3/2}$, resolved near-steps $H_s(J)$ attain the exponent $M$ even on an open interval right of $\xi=1$ where $M>3$ and the field admits an almost surely locally Hölder continuous modification. When $M=\infty$ ($0<\xi\le 1$), putting $k=\log(1/s)$, the fixed jump costs
\begin{equation}
-\log \Prob(X_s>t) \asymp_{\xi,t}
\begin{cases}
k(\log k)^{1-\xi}, & 0<\xi<1,\\
k(\log\log k)^{3/2}, & \xi=1,
\end{cases}
\label{eq:direct-inf}
\end{equation}
and the same two-sided order holds for the signed interval event $l<Y_s<u$.
\end{theorem}

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{scales.pdf}
\caption{(a)~Two candidate mean paths in a unit time block. The transverse velocities $\pm d f$ reverse halfway, leaving both at axial position $w=\sqrt{\bar V^2-d^2}$ instead of the straight-path endpoint $\bar V$. Their transverse gap produces longitudinal fluctuations of order $\sqrt{d}$ at $\xi=1$ (schematic). (b)~The comparison function $g_\epsilon(x)=[\min\{x,1/\epsilon\}]^{3/2}$ of Eq.~\eqref{eq:crossover}, with $1/0=\infty$. Coincident branches are drawn once. Markers locate the two illustrative cutoffs of $g_\epsilon$. The vertical axis measures the comparison function, not $\zeta_p$.}
\label{fig:scales}
\end{figure*}

\subsection{Why the borderline is different}
\label{subsec:intuition}

Over a short time $h$, selecting the better of two conditionally independent tracer branches buys a displacement of order $h^{1/\gamma}$, hence an effective speed $h^{1/\gamma-1} = h^{(\xi-1)/(2-\xi)}$. At $\xi=1/2$, speed diverges like $h^{-1/3}$, and repeated local choices give the lower bound in the $\sqrt{\log p}$ scaling of~\eqref{eq:phase}. By contrast, at $\xi=3/2$, the same choice gives speed $O(h)$ while the tracking error $h^{3/2}$ fits a dyadic induction with local failure probability at most $C\exp(-c h^{-1/4})$; a common velocity shift can therefore keep two entire tracer populations apart across scales at fixed probability per scale, producing finite saturation $M<\infty$.

At the critical roughness $\xi=1$, repeating a fixed local binary choice produces only $O(1)$ speed because $1/\gamma-1=0$. Nevertheless, transverse detours allow unbounded axial progress, as illustrated in Fig.~\ref{fig:scales}(a). At speed $V$, splitting into two broken paths with opposite transverse velocities $\pm d$ (reversed halfway so both share the same deterministic endpoint) incurs a geometric axial penalty $O(d^2/V)$ while generating longitudinal relative noise of order $\sqrt{d}$ from the transverse separation. Taking $d$ a small multiple of $V^{2/3}$ yields an axial speed gain of order $V^{1/3}$ per renormalization level, so $V_k^{2/3}$ grows linearly with level $k$ and $V_k\asymp (1+k)^{3/2}$. With $b$ sub-blocks per level and $\xi=1+\epsilon$, scale contraction reduces the inherited speed by $b^{-\epsilon/\gamma}$ per level, capping the effective hierarchy at order $\min\{\log\log p,\,1/\epsilon\}$ levels and producing the crossover scale of Fig.~\ref{fig:scales}(b).

In a two-state model exchanging a small fraction $\delta$ at each doubling of length, the surviving contrast after $j$ steps is $|1-2\delta|^j$, which still shifts $\zeta_p$ by an amount proportional to $p$. Conversely, a contrast of amplitude $1/j$ occurring with probability $2^{-jB}$ (zero otherwise) produces logarithmic exponent $B$ at every order $p$ yet---even multiplied by an independent Gaussian---cannot realize a fixed-amplitude jump at rate $B$. The transport estimates below control both leakage and the observed amplitude.

\section{Two distributions in one flow}
\label{sec:transport}

We recall the transport law of Ref.~\cite{Wen2026Fixed}, Supplemental Material, Secs.~S1.1--S1.2, Eqs.~(B5)--(B14). The joint kernels and the observation estimates are developed in SM, Secs.~2.1--2.3.

\subsection{The diffusion-selected entrance}
\label{subsec:entrance}

At positive cutoffs $m,\kappa>0$ and an ultraviolet frequency truncation on $u$, backward characteristics share the velocity field and carry independent molecular Brownian motions. Transversality removes the first-order drift; the diagonal velocity diffusion tensor is $D_m(0)/2$. Time reversal preserves the velocity law. Subtracting one separately sampled anchor tracer, the relative coordinates $X_i$ are continuous martingales with cross-bracket rate $d_m(x_i)+d_m(x_j)-d_m(x_i-x_j)+2\kappa(\delta_{ij}+1)I$, where $d_m(x)=D_m(0)-D_m(x)$.

In the limiting units the velocity coefficient $\sigma$ of the relative motions satisfies
\begin{align}
d(x) &= |x|^\xi\bigl[(1+\tfrac{\xi}{2})I - \tfrac{\xi}{2}\hat{x}\hat{x}^{\mathsf T}\bigr],\qquad d(0)=0, \label{eq:dtensor}\\
\sigma(x)\sigma(y)^* &= d(x)+d(y)-d(x-y), \label{eq:crossbracket}
\end{align}
with $d[X_i-X_j]_t=2d(X_i-X_j)\,dt$. The radial pair power $R_t=|X_i(t)-X_j(t)|^\gamma$ has generator $\gamma^2 R\partial_R^2+3\gamma\partial_R$. For $R_0=y$ and $u<1/(\gamma^2t)$,
\begin{equation}
\E_y\bigl[e^{u R_t}\bigr] = (1-\gamma^2 t u)^{-3/\gamma} \exp\!\left(\frac{y u}{1-\gamma^2 t u}\right).
\label{eq:laplace}
\end{equation}
Thus $R_t/(\gamma^2 t)$ is gamma distributed with unit scale and shape $3/\gamma+J$ conditional on a Poisson index $J$ of mean $y/(\gamma^2 t)$. At $m=0$, $\kappa>0$, the mean exit time from pair radii below $a$ is at most $a^\gamma/(3\gamma)$. In the limiting law away from zero the spherical heat clock $(1+\xi/2)\int dt/R_t$ diverges in probability as the initial radius shrinks. These facts select the isotropic, immediately separating entrance.

Local ellipticity and noncollision give convergence off the diagonals. A plane-wave comparison moving one start at a time extends it to coincidences. The selected finite-list laws compose across independent time slabs, scale by $(x,t)\mapsto(ax,a^\gamma t)$ and allow deletion of ordinary samples.

\subsection{Kernels and observation}
\label{subsec:kernels}

At positive cutoffs condition on the common velocity and sampled anchor. Write $K_t(x)$ for the resulting endpoint probability and $K_t\eta=\int K_t(x)\eta(dx)$. In the limit the joint kernel laws on finite time meshes are determined by the finite-list mixed moments~\cite{LeJanRaimond2004}.

By Gaussian mollification and the radial density expansion from~\eqref{eq:laplace}, for every $t>0$ the kernel admits an $L^2$ density with exact expected inner product
\begin{equation}
\begin{aligned}
\E\langle K_t(x),K_t(y)\rangle_2&=p_t^0(x-y),\\
p_t^0(z)&=\frac{\gamma\,e^{-|z|^\gamma/(\gamma^2 t)}}{4\pi\Gamma(3/\gamma)(\gamma^2t)^{3/\gamma}},
\end{aligned}
\label{eq:kernelL2}
\end{equation}
and mean-square input modulus $\E\|K_t(x)-K_t(y)\|_2^2 = 2[p_t^0(0)-p_t^0(x-y)]$. Truncating to radius $R\ge 2$ around an extra sample from $x$ and controlling the exterior by~\eqref{eq:laplace} upgrades~\eqref{eq:kernelL2} to mean full-TV continuity: at unit time, $\E\|K_1(x)-K_1(y)\|_{\TV} \le C'|x-y|^{\gamma/4}$ for $|x-y|\le 1$, uniformly near $\gamma=1$. Coupling weakly converging probability inputs independently of the kernel shows that output laws depend continuously on weak inputs in the \emph{strong} $L^1$ topology, and as $t\downarrow 0$,
\begin{equation}
\E\|K_t g - g\|_1 \longrightarrow 0
\label{eq:L1cont}
\end{equation}
uniformly over $L^1$-compact sets of densities $g$.

Given a finite signed input $\eta$, set $\mathcal{E}(\eta) = \iint C(x-y)\,\eta(dx)\eta(dy)$. The stationary scalar pairing $\langle \theta,\eta\rangle$ is a centered Gaussian mixture with random conditional variance $V(\eta) = \int_0^\infty \mathcal{E}(K_t\eta)\,dt$, in which all replicas share the same kernel and the anchor translation cancels. For $p=2n$, the scalar $L^p$ seminorm $N_p(\eta) = (\E|\langle\theta,\eta\rangle|^p)^{1/p}$ satisfies
\begin{equation}
\begin{aligned}N_p(\eta)^p &=(2n-1)!!\,\E[V(\eta)^n] \\
 &\le (2n-1)!!\,n!\,U(0)^n\|\eta\|_{\TV}^{2n},\end{aligned}
\label{eq:Npbound}
\end{equation}
where $U(r)=\int_r^\infty v^{-2-\xi}\int_0^v z^2|C(z)|\,dz\,dv$ is the absolute pair potential. Ordering the forcing ages gives one such bound per pair (SM, Sec.~2.2). Hence $N_p(\eta)\le C p\|\eta\|_{\TV}$; a window of length $h$ costs at most $C\sqrt{ph}\,\|\eta\|_{\TV}$.

Every nonzero finite signed measure $\eta$ produces strictly positive expected variance on the next unit window, even if its initial energy $\mathcal{E}(\eta)$ vanishes. Indeed, $C_t = P_t^{\mathrm{pair}}C$ is positive definite. If $\mathcal{E}(\eta)=0$, then $\widehat{\eta}$ vanishes on the support of the forcing spectrum $\mu$; choosing a nonzero real Schwartz function $g$ whose Fourier transform is supported in two opposite small balls where $\widehat{\eta}\neq 0$ and obeys $|\widehat{g}|\le |\widehat{\eta}|$, the observation of $\eta$ dominates that of $g$ at every age. Differentiating $\E[\mathcal{E}(K_t g)]$ at $t=0$ with the pair generator gives
\begin{equation}
\begin{split}
&c_\xi\!\int\!\mu(dv)\int\!\frac{|\Pi_k v|^2}{|k|^{3+\xi}}\\
&\quad\times\left[\tfrac12\!\sum_{\pm}|\widehat g(v\pm k)|^2-|\widehat g(v)|^2\right]dk>0,
\end{split}
\label{eq:obspos}
\end{equation}
where $\Pi_k = I - \hat{k}\hat{k}^{\mathsf T}$, since the subtracted term vanishes on the support of $\mu$ and open bands give nonparallel directions of positive measure. Hence $N_2$ is uniformly positive on strong $L^1$-compact sets of nonzero inputs.

\section{The pressure of surviving contrast}
\label{sec:pressure}

The retained mass of a dipole links the observable $S_p$ to an optimization over transport histories (SM, Secs.~3.1--3.3).

\subsection{An overlap test}
\label{subsec:overlap}

Release a unit dipole $\delta_x - \delta_y$ at unit separation $|x-y|=1$, with a separate anchor initially at one endpoint. At age $t>0$, cancel the common mass of the two conditional probabilities $K_t(x)$ and $K_t(y)$, set $D = \frac{1}{2}\|K_t(x)-K_t(y)\|_{\TV}$, and let $\rho_t$ be the product coupling of the two remainder measures divided by $D$ (zero if $D=0$), so that $\rho_t$ has total mass $D$.

For every even $p\ge 2$ and $z=\zeta_p$,
\begin{equation}
\begin{gathered}1\le B_p(z,t),\\ B_p(a,t)=\E\!\left[D^{p-1}\int|x'-y'|^a\,d\rho_t(x',y')\right].\end{gathered}
\label{eq:overlap}
\end{equation}
For $p>2$, split a dipole of dimensionless separation $s$ at age $s^\gamma t$: the young contribution on $[0,s^\gamma t]$ has $L^p$ norm $O(\sqrt{pt}\,s^{\gamma/2})$, while by scaling and Jensen's inequality on the probability measure $\rho_t/D$, the older $p$th moment is bounded by $\E[D^{p-1}\int S_p(s|x'-y'|)\,d\rho_t]$. Dividing the Minkowski inequality by $S_p(s)^{1/p}$ and sending $s\downarrow 0$ at fixed $p,t$, the young term disappears because $\zeta_p < p\gamma/2$ by~\eqref{eq:concavity}, while~\eqref{eq:fixedorder} and~\eqref{eq:Npbound} supply the global bound $S_p(r)\le C_p r^{\zeta_p}$, with integrable majorant from~\eqref{eq:laplace}.

At $p=2$ the young norm has the same order as $S_2(s)^{1/2}$. Instead, for $\eta_t=K_t(x)-K_t(y)$ the constant drift $3\gamma$ of the pair power cancels between same-sign and opposite-sign pairs, yielding
\begin{equation}
\E\!\left[-\frac{1}{2}\iint |x'-y'|^\gamma\,d\eta_t(x')\,d\eta_t(y')\right] = 1.
\label{eq:p2exact}
\end{equation}
Moreover, writing $|z|^\gamma$ as a positive constant times $\int [1-\cos(k\cdot z)]|k|^{-3-\gamma}\,dk$ shows that the square root of the quadratic form $-\frac{1}{2}\iint |x'-y'|^\gamma\,d\eta(x')\,d\eta(y')$ is a seminorm on zero-mass measures with finite $\gamma$ moment. Applying Jensen's inequality to the remaining dipoles under $\rho_t/D$ proves $1\le B_2(\gamma,t)$.

The overlap test~\eqref{eq:overlap} turns rapid quantitative overlap into a lower bound on $\zeta_p$. Specifically, for a large parameter $G$, if
\begin{equation}
\begin{gathered}t\le C/G,\qquad (p-1)e^{-H}\ge G,\\ \Prob(D>1-e^{-H})\le Ce^{-cG},\end{gathered}
\label{eq:overlap-crit}
\end{equation}
then $B_p(a,t)\le 1/2$ for all $0\le a\le c_1 G$ once $G$ is sufficiently large, forcing $\zeta_p > c_1 G$. Indeed, \eqref{eq:overlap-crit} gives $\E[D^{2p-2}] \le C e^{-c'G}$, while Cauchy--Schwarz pairs this with $\E\int |x'-y'|^{2a}\,d\rho_t \le C\exp(C' c_1 G)$ obtained from $\log_+ r \le r^\gamma/\gamma$ and~\eqref{eq:laplace} on the two ordinary marginals.

\subsection{From retained mass to physical moments}
\label{subsec:tvcomp}

Fix a scale factor $b>1$ and let $D_{1/b}$ denote spatial dilation by $1/b$ on measures. Define independent scale-step operators $T_i$ with the law of $T = D_{1/b}K_{b^\gamma-1}$. For an initial dipole $\eta_0 = \delta_x - \delta_y$ ($x\neq y$), put $\eta_j = T_j\cdots T_1\eta_0$ and let $U_j = \frac{1}{2}\|\eta_j\|_{\TV}$ be the retained contrast mass after $j$ steps; by scaling, $\eta_j$ has the law of $D_{b^{-j}}K_{b^{j\gamma}-1}\eta_0$.

\begin{proposition}[Retained mass]
\label{prop:tv}
For every fixed even $p\ge 2$, $b>1$, and $x\neq y$,
\begin{equation}
\E\bigl[U_j^p\bigr] \asymp_{p,x,y,b} b^{-j\zeta_p} \qquad (j\ge 1).
\label{eq:tvcomp}
\end{equation}
Furthermore, there exists $a_* = a_*(p,b,\xi)>0$ such that for all $j\ge 1$,
\begin{equation}
\E\bigl\|e^{a_*|\cdot|^\gamma}\eta_j\bigr\|_2^p \le C_{p,b,\xi,x,y}\, b^{-j\zeta_p}.
\label{eq:weightedL2}
\end{equation}
\end{proposition}

Apply~\eqref{eq:overlap} at time $b^{j\gamma}-1$ and rescale by $b^{-j}$. The left side becomes $|x-y|^z b^{-jz}$. The contribution from $|x'|,|y'|\le R$ is at most $(2R)^z\E U_j^p$. Using only~\eqref{eq:laplace} outside would require $R^\gamma$ of order $j$, losing a power of $j$.

To keep $R$ fixed, introduce the exponential spatial weight $W(\eta) = \frac{1}{2}\int e^{a|x|^\gamma}\,d|\eta|(x)$, choosing $a>0$ small enough that some $a'>a$ satisfies $a'/[b^\gamma - p a'\gamma^2(b^\gamma-1)] < a$. On the compact space of pairs of positive measures $(\mu_+,\mu_-)$ with $\int e^{a|x|^\gamma}d(\mu_++\mu_-)\le 2$, setting $g=\mu_+-\mu_-$, both $\E[W(Tg)^p]$ and $\E[N_p(Tg)^p]$ are continuous in the weak topology: mean-TV continuity from~\eqref{eq:kernelL2} controls the core, while Minkowski over the input variation, Jensen within each row, and~\eqref{eq:laplace} with parameter $a'$ provide uniform exponentially small $L^p$ tails for the weight $a$. By~\eqref{eq:obspos}, $\E[N_p(Tg)^p]$ can vanish only if $Tg=0$ almost surely, hence only if $\E[W(Tg)^p]=0$. Compactness and homogeneity therefore imply that for every $\delta>0$,
\begin{equation}
\E\bigl[W(Tg)^p\bigr] \le \delta W(g)^p + C_\delta\,\E\bigl[N_p(Tg)^p\bigr].
\label{eq:Witer}
\end{equation}
Inserting $g=\eta_{j-1}$ makes the last expectation an older moment bounded by $S_p(|x-y|b^{-j}) \le C_p b^{-j\zeta_p}$. Choosing $\delta < b^{-\zeta_p}$ and iterating yields $\E[W(\eta_j)^p] \le C b^{-j\zeta_p}$. Since the rescaled remainder marginals in the ball split are the Jordan parts of $\eta_j$, the exterior tail is now at most $C_p e^{-aR^\gamma/2}\E[U_j^{p-1}W(\eta_j)]$, allowing a large \emph{fixed} $R$ and completing~\eqref{eq:tvcomp}.

For~\eqref{eq:weightedL2}, volume preservation at smooth cutoffs gives $K_t\,dx\le dx$ in the limit. Thus $|K_tf|^2\le K_t|f|^2$ and $K_t$ contracts $L^2$. Splitting into independent slabs and using~\eqref{eq:kernelL2} gives all finite moments of the output $L^2$ norm. A fresh half-slab applied to $|f|^2$ yields $\E\|T\mu\|_4^p\le C\|\mu\|_{\TV}^p$. Interpolate this on the last step with the weighted TV estimate to get $a_*=a/3$ (SM, Sec.~3.2).

\subsection{Entropy and loss}
\label{subsec:pressure}

Represent a normalized contrast state by a pair of probability measures $f=(f_+,f_-)$ with difference $[f]=f_+-f_-$. Given $f$, let $P_f$ be the reference law of the raw transported pair $Y=(Tf_+,Tf_-)$. Define the one-step retention $q = \frac{1}{2}\|[Y]\|_1\in[0,1]$, and let $\mathcal{N}Y$ denote the normalized next state formed by the Jordan positive and negative parts of $[Y]$ divided by $q$ (with a fixed reset at $q=0$). For a dipole start, $U_j = \prod_{i=1}^j q_i$.

Allow a new conditional output law $Q_f$ given $f$. Call a pair $(\pi,Q)$ \emph{stationary} if under the joint law $\pi(df)Q_f(dY)$ the normalized output $\mathcal{N}Y$ has marginal $\pi$. Measure relative entropy (in nats), mean logarithmic loss, and spatial confinement by
\begin{align}
h &= H(\pi Q \mid \pi P),\qquad \ell = \E_{\pi Q}[-\log q], \nonumber\\
F(f) &= \log\int e^{c|x|^\gamma}\frac{f_+(dx)+f_-(dx)}{2},
\label{eq:entloss}
\end{align}
for a fixed constant $0<c<1/\gamma^2$.

\begin{theorem}[Attained pressure and zero-loss rate]
\label{thm:pressure}
For every fixed $b>1$ and every fixed even order $p\ge 2$, over stationary laws $(\pi,Q)$ satisfying the admissibility condition $\pi F < \infty$, the minimum is attained and equals
\begin{equation}
\min_{\pi,Q}(h + p\ell) = \lim_{j\to\infty} -\frac{1}{j}\log \E\bigl[U_j^p\bigr] = \zeta_p \log b.
\label{eq:pressure}
\end{equation}
Specializing to $b=2$ and setting $I(u) = \inf_{\ell\le u} h$ (over stationary admissible laws),
\begin{equation}
I(0) = \lim_{u\downarrow 0} I(u) = M\log 2,
\label{eq:I0}
\end{equation}
and the same identity holds with $2$ replaced by any $b>1$. At zero loss ($u=0$, i.e., $q=1$ almost surely at every step), the infimum $M\log b$ is unchanged even if the moment condition $\pi F<\infty$ is dropped.
\end{theorem}

\emph{Attainment.}---Tilting the $j$-step reference path by $U_j^p/\E[U_j^p]$ gives total relative entropy plus $p$ times total expected loss equal to $-\log \E[U_j^p]$. We combine~\eqref{eq:laplace} with variation domination to obtain the Lyapunov contraction
\begin{equation}
\begin{gathered}\E_{P_f}[q e^{F(\mathcal N Y)}]\le C e^{\alpha F(f)},\\ \alpha=[b^\gamma-c\gamma^2(b^\gamma-1)]^{-1}<1.\end{gathered}
\label{eq:lyap}
\end{equation}
Applying the entropy inequality to $(F(\mathcal{N}Y)\wedge n)+\log q$ along any history law with mean conditional entropies $h_i$ yields
\begin{equation}
\begin{aligned}(1-\alpha)\sum_{i=0}^{j-1}\E F(f_i)&\le\E F(f_0)+j\log C\\&\quad+\sum_{i=1}^j(h_i-\E\log q_i).\end{aligned}
\label{eq:Fsum}
\end{equation}
For bounded average cost and $\E F(f_0)=o(j)$ the time-averaged input laws are weakly tight by compact sublevels of $F$. Kernel smoothing makes the reference joint laws tight with the \emph{strong} $L^1\times L^1$ topology on raw outputs. This topology preserves cancellation: two disjoint striped densities could otherwise have the same weak limit. Convexity and binary entropy transfer tightness to the averaged tilted laws. Lower semicontinuity of entropy and $-\log q$ preserves the cost bound and excludes $q=0$. Normalization is then continuous, and the initial and final terms divided by $j$ vanish. This gives a stationary candidate with $\pi F<\infty$.

\emph{Lower bound.}---Conversely, start the stationary Markov chain with marginal $\pi$ ($\pi F<\infty$) and transition $Q$, and let $L_j$ be its $j$-step likelihood ratio against the reference from the same $\pi$. Since the negative part of each one-step log-likelihood has expectation at most $1/e$ and $h,\ell<\infty$, the ergodic theorem gives an almost-sure limit for $(\log L_j - p\log U_j)/j$ of mean $h+p\ell$. If this limit falls below $a$ with positive probability, the finite-path events $\log L_j-p\log U_j<ja$ have probabilities bounded away from zero for all large $j$, even after restricting both $f_0$ and $f_j$ to a sufficiently large common strong $L^1$-compact set of bounded $F$ (possible since stationary states are normalized output densities). On the terminal set, $N_p([f_j])\ge N_2([f_j])\ge c_0>0$ by~\eqref{eq:obspos}. For initial states restricted to that compact, change of measure bounds the reference expectation $\E[U_j^p N_p([f_j])^p]$ from below by $c' e^{-ja}$, whereas Jensen on $f_{0,+}\otimes f_{0,-}$, bounded $F$, and the global moment bound $S_p(r)\le C_p r^{\zeta_p}$ bound it above by $C_p b^{-j\zeta_p}$. Hence $a\ge \zeta_p\log b$, proving~\eqref{eq:pressure}.

\emph{Zero loss.}---For $b=2$, Eq.~\eqref{eq:pressure} gives $I(u)\ge\zeta_p\log 2-pu$. For $M<\infty$ the minimizers satisfy $\ell=O(1/p)$; applying~\eqref{eq:Fsum} in stationarity gives a subsequential zero-loss minimizer. This proves~\eqref{eq:I0}. The same extraction for arbitrary histories with $\E F(f_0)=o(j)$ shows that limsup average loss at most $u$ forces liminf average entropy at least $I(u)$. At zero loss the condition $\pi F<\infty$ can be removed by observing compact passages (Sec.~\ref{sec:fronts}).

Finally, for a unit point dipole, the probability $Q_j = \Prob(U_j=1)$ of retaining full contrast after $j$ steps satisfies $-j^{-1}\log Q_j \to M\log b$ in the extended sense (and by variation contraction between successive geometric ages, $-\log\Prob(D=1)/\log t \to M/\gamma$ as $t\to\infty$): $Q_j \le \E[U_j^p]$ bounds the probability from above via~\eqref{eq:tvcomp}, while for finite $M$ sending $p\to\infty$ in~\eqref{eq:overlap} at fixed $t=b^{j\gamma}-1$ eliminates $D<1$ and leaves $1 \le C_l b^{jM} Q_j^{1-1/l}$ by Hölder and~\eqref{eq:laplace} for every $l>1$. Converting full contrast into an observed scalar jump of prescribed amplitude requires the additional geometric argument of Sec.~\ref{sec:fronts}.

\section{Pursuit and simultaneous containment}
\label{sec:both}

Introduce a large logarithmic density budget $v$ and define the comparison rate
\begin{equation}
G_\xi(v) =
\begin{cases}
v^{1-\xi}, & 0<\xi<1,\\
[\min\{\log v,1/\epsilon\}]^{3/2}, & \xi=1+\epsilon,
\end{cases}
\label{eq:Gxi}
\end{equation}
where $0\le\epsilon\le\epsilon_0$ and $1/0=\infty$. The estimates below hold for large $v$, uniformly in this range for sufficiently small $\epsilon_0\le 1/20$ (SM, Sec.~4 and T1--T4). The same scale $G=G_\xi(v)$ controls two opposite operations:
\begin{enumerate}
\item \emph{Pursuit.}---From unit separation, at a time $t\le C/G$ the overlap $1-D$ is at least $e^{-H}$ with $H\le v/16$, except with probability at most $C e^{-cG}$.
\item \emph{Containment with return.}---For a fixed enlargement $B>1$, a transport block of duration at most $C/G$ (in starting units) iterates $j$ times from a centered unit dipole to retain net contrast at least $(1-C e^{-v/3})^j$ in two separated cores with probability at least $\exp(-C j G)$, with uniformly positive expected variance on an independent observing window even after a final dilation in $[1,B]$. For fixed $\xi>1$, exact containment with $B=2$ and constant block time has probability at least $e^{-C_\xi j}$ over $j$ blocks.
\end{enumerate}

Choosing $v = 6\log p$ in~\eqref{eq:overlap-crit} yields $\zeta_p > c G_\xi(6\log p)$. Conversely, running $j$ scaled blocks at baseline $s=B^{-j}$ and applying Jensen on the independent observing window gives
\begin{equation}
S_p(B^{-j}) \ge c_p\, e^{-C j G_\xi(v)}\bigl(1 - C e^{-v/3}\bigr)^{j p}.
\label{eq:upper-combine}
\end{equation}
Sending $j\to\infty$ at fixed $p$ shows $\zeta_p \log B \le C G_\xi(v) + C' p e^{-v/3}$. With $v=6\log p$, the leakage term is $O(p^{-1})$ and negligible, proving~\eqref{eq:phase}--\eqref{eq:crossover} (exact containment covers the rest of $1<\xi<2$). Moreover, substituting even orders $p\asymp u^{-1/2}$ (lower) and $p\asymp u^{-2}$ (upper, where the minimizing loss is $O(\zeta_p/p)<u$) into~\eqref{eq:pressure} determines the near-lossless entropy cost:
\begin{equation}
I(u) \asymp_\xi
\begin{cases}
\bigl(\log(1/u)\bigr)^{1-\xi}, & 0<\xi<1,\\
\bigl(\log\log(1/u)\bigr)^{3/2}, & \xi=1.
\end{cases}
\label{eq:Iu}
\end{equation}

\subsection{Critical detour gain and matching pursuit}
\label{subsec:pursuit}

A selection rule on a finite time mesh is said to have cost $H$ if, conditional on the elementary kernels, its endpoint distribution is dominated by $e^H$ times the ordinary kernel law. Choosing one of two candidates adds at most $\log 2$ to the larger cost, and concatenated costs add. Over unit time, taking the further of two conditionally independent replicas in direction $e$ achieves mean displacement $V_0 e$ with $V_0 = \frac{1}{2}\E|e\cdot(X_1-X_2)|>0$ by~\eqref{eq:laplace}, and hence speed $V_0 h^{1/\gamma-1}$ over time $h$.

For $0<\xi<1$, the single binary choice already yields unbounded speed as $h\downarrow 0$. For $\xi=1+\epsilon$ near one, we build a hierarchy of programs on $b^k$ elementary intervals (for a fixed large even integer $b$) satisfying
\begin{equation}
H_k \le C b^k,\qquad V_k \asymp (1+k)^{3/2},\qquad 0\le k\le c_*/\epsilon
\label{eq:detour-ind}
\end{equation}
(SM, T1 [Eqs.~(T1)--(T5)]). Define a straight reference at velocity $V e$ to be an ordinary replica translated by $V e$ times the mesh width after each elementary interval. We maintain inductively that the terminal $L^4$ error against a straight reference from the same start is at most $K\sqrt{1+a V^{2/3}}$. Over $b$ consecutive blocks of the level-$k$ program, scaling changes the available inherited speed to $\bar V = b^{-\epsilon/\gamma} V$. Pick a transverse unit vector $f\perp e$ uniformly on the circle, set $d = a\bar V^{2/3}$ and $w = \sqrt{\bar V^2-d^2}$, and run two candidate broken paths with velocities $w e \pm d f$ on the first $b/2$ blocks and $w e \mp d f$ on the second $b/2$ blocks, as depicted in Fig.~\ref{fig:scales}(a). For random endpoints $X^\pm$ with common deterministic part $w e$, taking the axial winner yields mean velocity $V' e$ with $V' = w + \frac{1}{2}\E|e\cdot(X^+-X^-)|$.

To lower-bound this axial gain and close the fourth-norm induction, we perform a \emph{reset comparison}: at each of the $b$ block starts, reset ordinary probes onto the two current positions and concatenate their relative martingale increments into $Z$. At block boundaries, the centered relative displacement equals $Z$ plus a martingale sum of zero-mean local selector errors whose maximal fourth norm is bounded by $E_0 = C K b^{1/2-1/\gamma}\sqrt{1+a V^{2/3}}$. With $R$ the maximal boundary error in fourth norm, $Z_* = \|\sup|Z|\|_4$, and $A_0$ the deterministic excursion, the bracket~\eqref{eq:crossbracket} and Burkholder--Davis--Gundy fourth-moment inequality give $R\le Z_*+E_0$ and $Z_*^2\le C(A_0^\xi+R^\xi+Z_*^\xi)$, whence $R+Z_*\le C(1+A_0^{\xi/2}+E_0)$ (SM, T1 [Eq.~(T3)]).

For the two candidates, $A_0\le 2d$ and the stepped triangle of mean transverse separation spends a fixed fraction of time above $d/2$. \emph{Conditional on $f$}, the projected bracket of $Z$ is at least twice the time integral of the probe separation to power $\xi$; applying Jensen conditional on $f$ (for $\xi\ge 1$) and orthogonality across blocks yields $\E[|e\cdot Z(1)|^2\mid f]\ge c d^\xi$. (Averaging the transverse mean vector over $f$ prior to Jensen would erase the separation.) Under $\bar V\ge V/2$, $d^\epsilon\ge 1/2$, and $(1+V)^\epsilon\le 2$, taking $b\ge K^2$ bounds the fourth norm by $C\sqrt{1+d}$, so interpolation gives $\E|e\cdot(X^+-X^-)| \ge c d^{3/2}/(1+d) - E_0$. Choosing $a$ small ensures that the quadratic geometric cost $d^2/\bar V$ is dominated by $d^{3/2}/(1+d)$ (their ratio is $\sqrt{a}\,\bar V^{-2/3}+a^{3/2}$), and taking $b$ large relative to $K,a$ absorbs $E_0$, yielding
\begin{equation}
c_a V^{1/3} \le V' - \bar V \le C_a V^{1/3}.
\label{eq:Vgain}
\end{equation}
Comparing each candidate against its own ordinary probe ($A_0=0$) and then to the new straight reference closes the fourth-norm induction. Because $V-\bar V \le C\epsilon(\log b)V$, the scaling loss stays below $\frac{1}{2}c_a V^{1/3}$ throughout $k < c_*/\epsilon$, summing $V_k^{2/3}$ linearly in $k$ and proving~\eqref{eq:detour-ind}.

We next assemble these fast descendants into a \emph{matching pursuit} starting at microscopic separation $m_0$ (SM, T2 [Eqs.~(T6)--(T7)]). Take $m_0=cv$, $V=V_0$, $H_*=\log 2$ for $\xi<1$, and $k=\lfloor\min\{c_*/\epsilon, c_2\log v\}\rfloor$, $m_0=e^{C_* k}$, $V=V_k$, $H_*=H_k$ for $\xi=1+\epsilon$, with $C_*>6\log b$ and $c_*,c_2$ sufficiently small. Thus $G_0 = V m_0^{1-\xi} \asymp G_\xi(v)$ and, in the second case, $m_0^\epsilon\le 2$. Whenever the gap $R$ exceeds the trigger $A_1(1+V)$, steer the first endpoint toward the second for one unit of time while advancing the second ordinarily, failing if $R\ge 2m_0$. Splitting the relative step into an ordinary pair step and a selected-minus-extra step yields radial drift at most $-V/2$. At or below the trigger, execute a maximal coupling of the two ordinary conditional kernels over duration $T_0 = \lceil C_{A_1}(1+V)^\gamma\rceil$, which preserves both marginals and succeeds with annealed probability at least $1/2$ by~\eqref{eq:kernelL2}; matched endpoints move together thereafter.

Before matching put $F_0=\min(R,2m_0)+P_0$, with credit $P_0=C_0(1+V)$; set $F_0=0$ afterward. Capping at $2m_0$ is essential when $\gamma<1$, because uncapped positive exponential moments of $R$ fail. On the truncated range the conditional increments satisfy $\E[\Delta F_0]\le -cV$ and $\E[(\Delta F_0)^2 e^{\lambda|\Delta F_0|}]\le C m_0^\xi$ for $\lambda = c_3 V/m_0^\xi$, making $\exp(\lambda F_0 + c_4\lambda V j)$ a supermartingale in the stopped decision count $j$. Exit or failure to match by $n_0 = \lceil C_1 m_0/V\rceil$ decisions therefore costs probability at most $C e^{-c G_0}$ (capping failed attempts near $\xi=1$ keeps total duration $T\le C m_0/V$).

Conditional on all elementary kernels, testing against any $\phi\ge 0$ shows that the ordinary future kernel applied at the selected position, discounted by $e^{-jH_*}$, is a supermartingale in the auxiliary draws; hence the matched diagonal submeasure divided by $e^{n_0 H_*}$ is dominated by \emph{both} ordinary terminal laws. By the averaged failure bound, the conditional matched mass before division is at least $1/2$ except with probability $O(e^{-c G_0})$. Rescaling to unit initial separation gives $t=T/m_0^\gamma\le C/G_0$ and $H=n_0 H_*+\log 2 \le v/16$, proving pursuit.

An immediate consequence for $\xi\le 1$ is that sending $v\to\infty$ yields positive overlap almost surely at every prescribed positive time $t>0$ (by contraction under continuation). Integrating against the initial product and using convexity of total variation extends this to arbitrary pairs of probability inputs, even singular or unbounded ones. No finite conditional entropy change can therefore convert a past-determined input into a lossless transition when $\xi\le 1$.

\subsection{Simultaneous containment and return}
\label{subsec:containment}

To obtain the matching upper bound on $\zeta_p$, we construct common solenoidal velocity drifts that keep two core populations separated. For the stack $S$ of~\eqref{eq:crossbracket} on a finite family of trajectories, integrating its pseudoinverse $S^+$ against the martingales and adjoining orthogonal cylindrical noise realizes any compact smooth solenoidal drift $u_t$ (vanishing at the anchor) via a Girsanov change of measure with likelihood $Z$ satisfying
\begin{equation}
\E[Z^2] \le \exp\!\left(C_\xi \iint |\widehat{u}_t(k)|^2 |k|^{3+\xi}\,dk\,dt\right)
\label{eq:girsanov}
\end{equation}
(SM, T3 [Eq.~(T8)]). Compressing a fixed unit-time drift into time $T$ costs $O(1/T)$ in the logarithm of the second moment, independently of the number of tracers.

\emph{A weighted time tree.}---We first show that for $N=\lceil e^v\rceil$ starts in a bounded set, over time $T=c/G_\xi(v)$ (with $c$ small), the probability that \emph{any} particle deviates from its prescribed straight translation by more than a fixed tolerance is arbitrarily small (SM, T3.1--T3.2 [Eqs.~(T9)--(T14)]). Rescale to unit time and multiply distances by $T^{-1/\gamma}$, subtract each group's common drift, and freeze detrended targets $x(t)$ at first crossing; we seek a maximal excursion bound $C_\delta S_0$ with failure probability $\delta$ for starts and velocities bounded by $K_0 S_0$, where $S_0^\gamma \asymp G_\xi(v)$.

On dyadic levels $0\le j\le J$ with cell length $h=2^{-j}$ and $R_j = h^{1/\gamma-1}$, we construct a countable family of shared reference martingales driven by the same noise with constant velocities and lattice starts on mesh $h D_j$. For $\xi<1$, set $J=\lceil\log_2 v\rceil$, $S_0=R_J$, and $D_j=R_j$. In the critical and crossover range $\xi=1+\epsilon$, set
\begin{equation}
\begin{gathered}J=\lceil4\log_2 v\rceil,\qquad w_j=2^{-j\epsilon/2},\\ W=\sum_{j=0}^J w_j,\qquad S_0=W^{3/2},\end{gathered}
\label{eq:treeweights}
\end{equation}
with $D_j = W$; note that $W\asymp \min\{\log v,1/\epsilon\}$ and $S_0^\gamma \asymp G_\xi(v)$ because $W^{\epsilon}=O(1)$.

For each target and dyadic cell $I=[s_0,s_0+h]$, round $x(s_0)$ to $z_I$ and write $M_I$ for the martingale part of a reference started there at velocity $v_I$ in the moving frame, with $M_I(s_0)=0$. Define $a_I = [x(s_0+h)-x(s_0)-M_I(s_0+h)]/h$. Working \emph{upward} from the leaves ($v_I=0$, $e_I=a_I$, $g_I=0$), use the left and right children $L,R$ to set $m_I=(a_L+a_R)/2$, $g_I=|a_L-a_R|/2$, $e_I=a_I-m_I$, and take $v_I=0$ ($\xi<1$) or round $m_I$ to mesh $D_j$ ($\xi\ge 1$). Although this retrospective record looks into the future, all exponential estimates are proved first for every \emph{fixed predictable record}, and only then applied to the realized record via a union bound. For each parent-child edge $(I,U)$, define the score $q_{I,U}\ge 1$ as the smallest value for which the maximal change of the martingale difference on $U$, divided by $h$, is at most $C[R_j q_{I,U}^{1/\gamma} + R_j^{\gamma/2} B_{I,U}^{\xi/2}\sqrt{q_{I,U}}]$, where $B_{I,U}$ combines the child's initial reference gap divided by $h$ and $|v_U-v_I|$. Stopping when the difference changes by $h l$ controls the bracket by $Ch^{1+\xi}(B_{I,U}+l)^\xi$, so each score has a bounded conditional exponential moment. Setting $Q_I = q_{I,L}+q_{I,R}$ yields
\begin{equation}
|e_I| \le C\bigl[R_j Q_I^{1/\gamma} + R_j^{\gamma/2}(B_I^0)^{\xi/2}\sqrt{Q_I}\bigr],
\label{eq:eIbound}
\end{equation}
with $B_I^0 = R_j+|a_L|+|a_R|$ ($\xi<1$) or $W+g_I+|e_L|+|e_R|$ ($\xi\ge 1$). Encoding the root and child integer offsets with probabilities proportional to $(1+|n|)^{-6}$ bounds the code cost per recorded node by $\ell_I = C[1+\log(1+B_I^0/D_j+Q_I)]$. Because terminal comparisons for fixed data occur on disjoint time intervals, successive conditioning and a subtree union bound show that outside an arbitrarily small exceptional event, simultaneously for every level-$j$ subset $A$ ($j<J$) and its ancestor sets $A_i$,
\begin{equation}
\sum_{I\in A} Q_I \le C_\delta\!\left[\ell_* + \sum_{i=0}^j \sum_{I\in A_i} \ell_I\right],
\label{eq:treescore}
\end{equation}
where $\ell_*=C[1+\log(1+K_0 S_0+|v_{\rm root}|)]$ bounds the root cost. No target index is charged. At the leaves a separate union over the $N$ targets bounds $\sum_{I\in A} Q_I^*$ by $C_\delta[\log N + m\log(e2^J/m)]$ for $|A|=m$, using the adapted target-to-reference scores $Q_I^*$ (SM, T3.1).

Let $B_1 = \sum_{j=0}^J \langle |e|\rangle_j$ be the summed level mean error. For $\xi<1$, taking $A$ to be all cells of level $j$ in~\eqref{eq:treescore} controls $q_j = \langle Q\rangle_j$, and geometric decay of $R_j/S_0$ in $J-j$ closes $B_1 \le C_\delta S_0$ via~\eqref{eq:eIbound}.

In the critical range, whole-level averaging would lose an extra logarithm. Instead, equip levels with the weighted law $w_j/W$ of~\eqref{eq:treeweights} and a uniform cell per level. Along a uniform time branch, the martingale of conditional means of $\sum_j e_{I_j}$ has differences of lengths $g_I$. Their square function satisfies a weak $L^1$ bound $C B_1$, yielding $\|g\|_{r_*} \le C B_1/\sqrt{W}$ for $r_*=7/8$. Applying Hölder with exponent $6$ in the \emph{sparse} subset bound~\eqref{eq:treescore} to the $m$ largest scores of level $j$ bounds the rank-$m$ score and hence the weighted $L^3$ norm $\|Q\|_3$ in terms of $\|\ell\|_6$. Using $\|\log(1+U)\|_6 \le C[1+\log(1+\E U^{r_*})]$ and Hölder $(3/2,3)$ in~\eqref{eq:eIbound} closes $B_1 \le C_\delta W^{3/2} = C_\delta S_0$. Since $|a_{\mathrm{root}}|\le B_1$, only polynomially many root references remain admissible, and a union bound with failure probability $6\exp(-c_{K_0} S_0^\gamma)$ per reference finishes the maximal estimate.

\emph{All samples at once for fixed $\xi>1$.}---When $0<\gamma<1$ is fixed, a direct multi-scale $\eta l_j$-net ($l_j = l_0 2^{-\beta j}$, $1<\beta<1/\gamma$, $2^{1-\beta}+4\eta<1$) controls parent-child deviations on intervals of length $T 2^{-j}$ with failure probability bounded by $C e^{-c/T}$ \emph{independently} of the sample count $N$ (SM, T3.3). The stopped comparison has an exponential factor $\exp[-c2^{(1-\beta\gamma)j}/T]$; send the depth to infinity at fixed $N$ first. Shift two balls of radius $\rho$ centered at $\pm e/2$ to $\pm e$ in short fixed time and rescale by $1/2$. Removing the Girsanov shift via~\eqref{eq:girsanov} and Cauchy--Schwarz \emph{before} sending $N\to\infty$ gives a uniform lower bound on $\E[(r_+ r_-)^N]$, where $r_\pm$ are the conditional core retention probabilities. Sending $N\to\infty$ proves $r_+ = r_- = 1$ simultaneously with fixed positive probability, producing an exactly lossless step at fixed $\xi>1$.

\emph{Pathwise return.}---For the uniform estimate~\eqref{eq:Gxi} we must prevent accumulation of leakage over arbitrarily many steps. Use a two-slab event (SM, T4) acting on signed inputs $g$ of zero mass, full TV two and finite second absolute moment. Put
\begin{align}
m(g) &= \tfrac{1}{2}\int \sgn(x\cdot e)\,dg(x),\qquad d_g = 1-m(g), \nonumber\\
W_O(g) &= \int_O (1+\beta_0|x|)\,d|g|(x),
\label{eq:return-class}
\end{align}
where $O$ is the complement of the two cores of radius $\rho$ around $\pm e/2$, and the plane is assigned to the positive side, so $d_g$ is the total wrong-sign mass. Fix the invariant class $d_g\le d_0$ and $W_O(g)\le \Delta = e^{-v/3}$.

On a \emph{first (free) slab} of duration $c_0/G$, choosing $\rho$ small fits the pursuit time $C(2\rho)^\gamma/G$ inside the slab. Matching each core's wrong-sign mass against an equal portion of its majority mass using pursuit (Sec.~\ref{subsec:pursuit}) forces the retention $q=\frac{1}{2}\|Y\|_{\TV}$ of the raw signed output $Y$ to obey
\begin{equation}
1 - q \ge \tfrac{1}{2} e^{-v/16}\bigl(d_g - W_O(g)\bigr)_+
\label{eq:purge}
\end{equation}
with high probability. On an independent second slab of duration $c_1/G$, pick one of the cores fairly, translate its center outward by $B-1$ with a solenoidal drift supported near the moving tube, subtract the new midpoint and divide by $B$. The random recentering preserves the reference law of later observations. Write $Z$ for the rescaled endpoint. For $|x|\le R_0$ at least one orientation avoids $x$; in that orientation the particle remains nearby with probability at least $0.95$, hence lands in the stationary core for $(R_0+2)/B<\rho/2$. Outside this ball use $\E_{\sh}|Z|^2\le C(1+|x|^2/B^2)$. Averaging over both orientations \emph{before} imposing any tracking event gives
\begin{equation}
\E_{\sh}\bigl[(1+\beta_0|Z|)\ind_O(Z)\bigr] \le (1-2c_r)(1+\beta_0|x|)
\label{eq:return}
\end{equation}
for a fixed constant $c_r>0$ (e.g., $c_r=1/10$).

To pass from individual trajectories to the actual conditional kernel output without assuming independence under the shifted measure, we draw $n$ ordinary replicas from each normalized input restriction. Because replicas are conditionally independent given the kernels under the \emph{original} law, Cauchy--Schwarz at fixed orientation with the likelihood bound~\eqref{eq:girsanov} links the conditional kernel average $\bar\phi$ and empirical average $\phi_n$ of any endpoint test $\phi$:
\begin{equation}
\E_{\sh}|\bar\phi - \phi_n| \le e^{C G}\bigl(\E_{\orig}|\phi|^2/n\bigr)^{1/2}.
\label{eq:bridge}
\end{equation}
For $N=\lceil e^v\rceil$ probes per core, tracking success makes empirical misdelivery zero. Here $G=o(v)$ at each fixed $\xi<1$ and uniformly in the crossover range. By~\eqref{eq:bridge} and Markov, outside a further exceptional event of vanishing probability the actual weighted misdelivery to the exterior or opposite core is $O(e^{-2v/5})=o(\Delta)$. Adding sufficiently many untracked exterior probes (which incur no extra likelihood cost) transfers~\eqref{eq:return} to the exterior contribution of $W_O(Y)$, bounding it by $(1-c_r)\Delta$ with positive shifted probability.

Choose the tracking and cancellation errors smaller than the exterior success margin. Since the second-slab likelihood has mean one given the first slab, combining these events with~\eqref{eq:purge} yields $W_O(Y/q)\le\Delta$, $m(Y)\ge (1-C\Delta)m(g)$, and $d_{Y/q} \le d_g + C\Delta - (1-2d_0)(1-q)\le d_0$ (for $d_0<c_r/4$, since~\eqref{eq:purge} absorbs $O(\Delta)$ whenever $d_g\ge d_0/2$). Removing the shift via Cauchy--Schwarz yields a path event of reference probability at least $e^{-C G}$ that iterates across $j$ steps; multiplying the unnormalized net-mass bounds gives surviving contrast at least $(1-C\Delta)^j$. Finally, compactness of the core-restricted weak closure and analyticity of Fourier transforms on the open forcing band ensure uniformly positive expected observation variance on a fixed window even after any final dilation in $[1,B]$, completing~\eqref{eq:upper-combine} and Theorem~\ref{thm:phase}.

\section{From transport cost to physical fronts}
\label{sec:fronts}

The cost of an observed jump has two ingredients: survival over the central range of scales and observation at the specified distance and amplitude (SM, F1--F4).

\subsection{Compact passages and exact-baseline fronts}
\label{subsec:front-proof}

Fix $b>1$, $r_0=b^{-j}$, and a strong $L^1\times L^1$-compact set $\mathcal{D}$ of mutually singular probability pairs. Under the reference law from an independent initial state, let $E_j$ be the lossless passage event that both the initial and terminal states belong to $\mathcal{D}$ and $q_1=\cdots=q_j=1$.

For suitable fixed $R\ge1,c>0,a>0$ and all large $j$ we have
\begin{equation}
R \le S = s/r_0 \le bR \quad\Longrightarrow\quad \Prob\bigl(G_s(a)\bigr) \ge c\,\Prob(E_j),
\label{eq:compact-conv}
\end{equation}
Condition on the central kernels on $E_j$, whose composed transport is $T$ ($T[f_0]=[f_j]$). Prepend a fresh slab of duration $\tau r_0^\gamma$ and append an independent unit observing window whose conditional Gaussian standard deviation $N(\mu)$ satisfies $N(\mu)\le \|\mu\|_{\TV}$. By~\eqref{eq:obspos}, compactness of $\mathcal{D}$, and strong $L^1$ continuity~\eqref{eq:L1cont}, for small $\tau$ there is uniformly positive probability over these extra windows that the distance $d_N(z,z') = N(T K_\tau(z)-T K_\tau(z'))$ exceeds $\lambda>0$ on a set of pairs $(z,z')\in B_S^2$ of uniformly positive volume fraction over $R\le S\le bR$. Indeed its mean under $f_{0,+}\otimes f_{0,-}$ is bounded below on the successful windows by Jensen. Tightness and uniform absolute continuity of the compact family of product densities convert positive mass to positive volume.

To isolate a pair at the \emph{exact} baseline $s = S r_0$ without assuming isotropy of the central histories on $E_j$, sample $z$ uniformly in $B_S$ together with two independent uniform unit vectors $u_1,u_2$, setting $w=z+Su_1$ and $z'=w+Su_2$. Because the conditional density of $z'$ given $z$ is $(8\pi S^2|z'-z|)^{-1}$ on $0<|z'-z|<2S$, it dominates $\frac{1}{12}$ of the uniform density on $B_S$. Restricting to $z'\in B_S$ and $d_N(z,z')>\lambda$, the involution $(z,u_1,u_2)\mapsto (z',-u_2,-u_1)$ preserves the restricted measure, and by the triangle inequality at least one leg exceeds $\lambda/2$. Hence the first leg $(z,w)$ of exact length $S$ satisfies $d_N(z,w)>\lambda/2$ with uniformly positive conditional probability $c_1>0$. Since the full conditional variance $V$ dominates $d_N^2$ and has expectation given the central history at most $4+4U(0)$ from~\eqref{eq:Npbound}, $V$ falls in a fixed interval $[\lambda^2/4, B_0]$ with probability at least $c_1/2$, whereupon conditional Gaussian sampling places $Y_s\in(l,u)$ with probability at least $c_2>0$.

For a neighbor $y'$ of $y\in\{z,w\}$ in initial units, variation contraction yields (SM, F1, Eq.~(F3))
\begin{equation}
\begin{split}
&\E\bigl[|\theta(r_0 y)-\theta(r_0 y')|^2\mid\text{central history}\bigr] \\
&\le 4\tau r_0^\gamma+(1+U(0))\E\|K_\tau(y)-K_\tau(y')\|_1^2.
\end{split}
\label{eq:neighbor}
\end{equation}
Choose $a$ small via~\eqref{eq:kernelL2} and then $j$ large. Markov bounds the probability of either bad fraction exceeding $\eta$ by $c_2/2$. Homogeneity and isotropy under the unconditional law now give~\eqref{eq:compact-conv}.

For any finite-entropy stationary lossless law, the states are mutually singular density pairs. If the ergodic limit of $\log L_j/j$ is below $a_0$ with positive probability, restricting endpoints to a sufficiently large strong compact and requiring $\log L_j<ja_0$ gives $\Prob(E_j)\ge c e^{-j a_0}$ by change of measure. Equation~\eqref{eq:compact-conv} and Markov at every fixed order force $a_0\ge M\log b$. This proves the unrestricted zero-loss assertion of Theorem~\ref{thm:pressure}. For finite $M$ the minimizing law therefore has likelihood rate $M\log b$ almost surely. One compact of mass above $0.9$ gives $\Prob(E_j)\ge\tfrac12 e^{-j(M\log b+\nu)}$ for every $\nu>0$ and all sufficiently large $j$. Choosing $j$ by~\eqref{eq:compact-conv} proves the first front exponent.

To obtain the resolved half-ball front $H_s(J)$ for any prescribed $J\ge 1$ (SM, F2), use a strictly interior amplitude interval and the first leg above at $S=R$ to provide landing targets $z,w=z+R u_1$ on a line clear of $B_\rho(0)$, discarding a placement fraction $O((\rho/R)^2)$. Set the actual baseline scale $d=s/r_0\in[\beta,b\beta]$ for a small fixed $\beta>0$. Inside the ball of radius $Jd$ around the midpoint, excise a thin central strip of half-width $\alpha d$ (contributing volume fraction below $\eta/2$ in each half). On a fresh first slab of length $\sigma_0 r_0^\gamma$, apply a solenoidal drift of bounded likelihood second moment $e^{C/\sigma_0}$ that rigidly translates the two trimmed half-balls outward---maintaining separation at least $2\alpha\beta$ and staying clear of the anchor---so that the two designated endpoints are aimed at $z$ and $w$. Finite probes via~\eqref{eq:bridge} control the missed mass under the shift, while Jensen and~\eqref{eq:neighbor} control scalar deviations across both trimmed halves relative to the downstream values at $z,w$. The Girsanov tilt is removed by Cauchy--Schwarz \emph{conditionally on each successful central history} before multiplying by $\Prob(E_j)$, paying only a fixed constant factor rather than squaring $\Prob(E_j)$. Combining this with the fixed-order Markov upper bound proves~\eqref{eq:front-prob}. Take an interval above $t$ for the lower bound on $\Prob(X_s>t)$; fixed-order Markov gives the reverse.

\subsection{Direct jump costs and moment selection}
\label{subsec:direct}

For $M=\infty$ we need an estimate uniform in the order. With $v=6\log p$ and $a = c_1 G_\xi(v) < \zeta_p$, the quantity $D_p = \sup_{s>0} s^{-a/p} S_p(s)^{1/p}$ is finite by~\eqref{eq:fixedorder} and~\eqref{eq:Npbound}. Applying the young/old decomposition of~\eqref{eq:overlap} at actual separation $s<1$ gives $s^{-a/p} S_p(s)^{1/p} \le C\sqrt{p} + 2^{-1/p} D_p$ (since $a/p<\gamma/2$), while for $s\ge 1$ the left side is at most $Cp$. Solving for $D_p$ yields
\begin{equation}
S_p(s) \le \bigl(C p^{3/2}\bigr)^p s^{c G_\xi(\log p)}.
\label{eq:unif-moment}
\end{equation}
Choosing an even order $p$ within $2$ of $\sqrt{k}$, where $k=\log(1/s)$, makes the prefactor cost $O(\sqrt{k}\log k)$ in log-probability, giving the upper probability bound for~\eqref{eq:direct-inf}. For the lower probability bound, take $j$ with $1\le s B^j < B$ and run $j$ steps of the pathwise return block of Sec.~\ref{subsec:containment} with $v=6\log j$: this retains net contrast at least $1/2$ over bounded total physical time with probability $\exp(-O(j G_\xi(\log j)))$, after which the independent observing window and Gaussian sampling hit any fixed interval $(l,u)$ with probability bounded away from zero. This proves~\eqref{eq:direct-inf} directly.

Even for slowly weakening thresholds $w_s\downarrow 0$ satisfying $\log w_s = o(|\log s|)$, both $X_s>w_s$ and the band $w_s < X_s < 2w_s$ retain exponent $M$ (SM, F3). By contrast, under the fixed-order moment tilt $X_s^p/S_p(s)$, any fixed positive threshold or bounded front event~\eqref{eq:front-prob} has vanishing probability $s^{M-\zeta_p+o(1)}$ when $M<\infty$; indeed, neighboring moment ratios force $\log X_s/\log s$ to concentrate inside every open neighborhood of
\begin{equation}
\left[\frac{\zeta_{p+2}-\zeta_p}{2},\; \frac{\zeta_p-\zeta_{p-2}}{2}\right].
\label{eq:tilted-band}
\end{equation}

\subsection{Resolution and continuity}
\label{subsec:geometry}

Let $B_r(t,c)$ denote the event that inside a ball of radius $r$, more than fraction $c$ of ordered point pairs differ in scalar value by more than $t$.

When $M<\infty$, using $H_s(1)$ for the lower bound and integrating~\eqref{eq:fixedorder} over pairs for the upper bound gives $\Prob(B_s(t,c)) = s^{M+o(1)}$ for every fixed $0<c<1/2$ and $t>0$. Consequently, on a three-dimensional mesh of order $s^{-3}$ sites in a bounded domain, the expected number of marked fronts is $s^{M-3+o(1)}$, without requiring spatial independence.

Rounding centers and radii to a comparable dyadic grid and summing covering costs $O(2^{-i(h+\zeta_p-3)})$ over levels $i$ for $h>3-\zeta_p$ and then increasing $p$ shows that the limsup set of centers marked at arbitrarily small radii has almost surely Hausdorff dimension at most $3-M$ when $M\le 3$, and is almost surely empty when $M>3$. Moreover, whenever $M>3$, choosing a single even order $p$ with $\zeta_p>3$ implies by Kolmogorov continuity that $\theta$ admits a modification locally Hölder continuous of every order below $(\zeta_p-3)/p$. By Theorem~\ref{thm:phase}, $M(1+\epsilon)\asymp \epsilon^{-3/2}$ exceeds $3$ on an open interval immediately to the right of $\xi=1$: throughout this continuous saturated regime, resolved near-step fronts $H_s(J)$ remain possible with probability $s^{M+o(1)}$, even though their expected count in a bounded region vanishes as $s\downarrow 0$.

\section{Dissipation and the two orders of limits}
\label{sec:dissipation}

We next compare two measurements: dissipation in a shrinking shell at fixed order, and extreme contrasts at a fixed positive separation (SM, D1--D3).

\subsection{Weak zero-diffusivity dissipation limit}
\label{subsec:weakdiss}

At positive cutoffs, set $Y = \theta(x+se)-\theta(x)$, $g_1=\nabla\theta(x)$, $g_2=\nabla\theta(x+se)$, and let $P_s$ denote the law of $Y$. Define positive weighted measures $Q_s^\Sigma$ and $Q_s^c$ by weighting $P_s$ respectively by $\kappa(|g_1|^2+|g_2|^2)$ and $\kappa|g_2-g_1|^2$. Write $\Delta_s = \partial_s^2 + 2s^{-1}\partial_s$, $\mathcal{L}_a = s^{-2}\partial_s s^2 a(s)\partial_s$, and $U_F(s)=\E[F(Y)]$. Let $a_m$ be the longitudinal entry of $d_m$ and $A_F=(1-C(s))\langle F'',P_s\rangle$. Smooth-cutoff stationarity yields
\begin{equation}\begin{gathered}
\mathcal L_{2\kappa+a_m}U_F=\langle F'',Q_s^\Sigma\rangle-A_F,\\
\mathcal L_{a_m}U_F=\langle F'',Q_s^c\rangle-A_F,\\
\kappa\E[(\Delta\theta_2-\Delta\theta_1)F'(Y)]=-\langle F'',Q_s^c\rangle,\label{eq:diss-id}
\end{gathered}\end{equation}
where $Q_s^\Sigma(\R)=1$ by one-point energy balance and $Q_s^c(\R)=1-\kappa\Delta_s S_2\le 2$ (SM, D1 [Eq.~(D1)]).

At fixed $m,\kappa>0$, comparing two nested ultraviolet cutoffs driven by the same noises gives mixed gradient covariance $\E[\nabla\theta^{(i)}\cdot\nabla\theta^{(j)}] = 1/(2\kappa+a_{ij}(0))$, where $a_{ij}(0)$ is half the unmatched longitudinal variance. Its vanishing ensures mean-square gradient convergence as the ultraviolet cutoff is removed and identifies both $Q_s^\Sigma$ and $Q_s^c$ on bounded continuous tests. Test~\eqref{eq:diss-id} against smooth compactly supported contrast functions $\psi=F''$ (with linear-growth $F$) and compactly supported radial annulus functions $w(s)$. Move both spatial derivatives onto $w$ and use the moment bounds from~\eqref{eq:Npbound} on the primitives. As $m\downarrow0$ and then $\kappa\downarrow0$, both $ds\,Q_s^\Sigma(dy)$ and $ds\,Q_s^c(dy)$ converge weakly in joint annulus-contrast tests to a \emph{common} limiting measure $ds\,Q_s(dy)$ with separation marginal $ds$, including convergence of moments in $y$. Testing the third line of~\eqref{eq:diss-id} yields the distributional identity
\begin{equation}
H_s^{\diss} P_s = \partial_y Q_s,
\label{eq:Hdiss}
\end{equation}
where the left side denotes the distributional limit of the law weighted by $\kappa(\Delta\theta_2-\Delta\theta_1)$. Regressing each gradient on $Y$ conditional on $u$ at smooth cutoffs represents the weighted law as a positive mixture of $\phi_v(y)$ and $(y^2/v)\phi_v(y)$ (where $\phi_v$ is the centered normal density of variance $v$); compactifying the variance line at $0$ and $\infty$ produces smooth densities for $Q_s$ off $y=0$ for Lebesgue-almost every $s>0$.

The short-window bound below gives $P_s(\{0\})=0$ for each $s>0$. Choose $0\le F_\delta''\le1$ smooth, supported in $[-\delta,\delta]$, equal to one at zero, with both primitives zero there. Since $|F_\delta(y)|\le 2\delta|y|$, Eq.~\eqref{eq:diss-id} gives for any nonnegative annulus test $w$,
\begin{align*}
\int w(s)Q_s(\{0\})\,ds&\le C_w\delta+\int w(s)(1-C(s))\\
 &\qquad\times P_s([-\delta,\delta])\,ds\to0.
\end{align*}
Thus $Q_s$ has no atom at zero and $Q_s\ll dy$ for almost every positive separation.

\subsection{Exact annular dissipation response}
\label{subsec:annular}

Let $Q_j(s) = \int y^j\,Q_s(dy)$ and fix a smooth, nonnegative, nonzero radial test $w$ compactly supported in $(0,\infty)$. Moving the adjoint of $\mathcal{L}_{s^\xi}$ onto $w$ before invoking~\eqref{eq:fixedorder} avoids differentiating the $O(s^{\omega_p})$ remainder and yields, via $\mathcal{L}_{s^\xi} s^z = z(z+3-\gamma)s^{z-\gamma}$, for $z=\zeta_p$ the leading moment (SM, D2 [Eq.~(D2)])
\begin{equation}
\begin{split}
&\int w(t) Q_{p-2}(st)\,dt=\frac{z(z+3-\gamma)}{p(p-1)} K_p s^{z-\gamma}\\
&\qquad\times \int w(t)t^{z-\gamma}\,dt+o(s^{z-\gamma}),
\end{split}
\label{eq:Qmom}
\end{equation}
since the forcing contribution is $O(s^{2+\zeta_{p-2}})$ and $\zeta_p-\zeta_{p-2}\le\gamma$. For $p=2$ the coefficient gives unit mass. Put $A_p(r)=Q_{p-2}(r)-(1-C(r))S_{p-2}(r)$. Define the dimensionless response
\begin{equation}
\mathcal R_p(s)=\frac{2(p-1)}{3\gamma}\frac{\int w(t)(st)^\gamma A_p(st)\,dt}{\int w(t)S_p(st)\,dt}.
\label{eq:Rdef}
\end{equation}

\begin{theorem}[Annular dissipation response]
\label{thm:annular}
For each even $p=2n\ge2$ and every such $w$,
\begin{equation}
n\lim_{s\downarrow 0} \mathcal{R}_{2n}(s) = \frac{\zeta_{2n}(\zeta_{2n}+3-\gamma)}{3\gamma}.
\label{eq:Rlim}
\end{equation}
\end{theorem}

Use $t^\gamma w(t)$ in~\eqref{eq:Qmom} to obtain~\eqref{eq:Rlim}. By Theorem~\ref{thm:phase}, the right-hand side of~\eqref{eq:Rlim} converges to $M(M+3-\gamma)/(3\gamma)$ when $1<\xi<2$, has order $(\log\log n)^3$ at $\xi=1$, and has order $(\log n)^{2(1-\xi)}$ for $0<\xi<1$. In every regime, the unmultiplied limit $\lim_{s\downarrow 0}\mathcal{R}_{2n}(s)$ vanishes as $n\to\infty$. By contrast, a linear relaxation calibrated at second order ($\int y H_s^{\diss} P_s = -1$, slope $-1/S_2(s)$, corresponding to $J_2/(2S_2)$ of Ref.~\cite{Kraichnan1997}, Eqs.~(8)--(9)) would yield $Q_{p-2} = S_p/[(p-1)S_2]$ and unit limiting response $\mathcal{R}_{2n}\to 1$ at all orders. 

At fixed $p$, contrasts above any fixed $t_0>0$ contribute a vanishing fraction of the annular dissipation moment (by~\eqref{eq:Qmom} at order $p+2$ and the factor $t_0^{-2}$), and under successive annular power tilts the mean dissipation scales as $s^{\zeta_p-\zeta_{p-2}-\gamma}$, strictly ordered by~\eqref{eq:concavity}.

\subsection{Extreme contrasts at fixed separation}
\label{subsec:fixedtail}

Now take $n\to\infty$ or $y\to\infty$ at fixed $s>0$. Write $V_s=V(\delta_{x+se}-\delta_x)$ for the full conditional variance.

\begin{theorem}[Moment growth and scaled score]
\label{thm:fixedtail}
At every fixed $s>0$, there exist $1<B_0<\infty$ and constants $c,C,C_s>0$ such that
\begin{equation}
\Prob(V_s > cT) \ge \exp(-C T^{B_0}) \qquad (T\gg 1),
\label{eq:Vs-tail}
\end{equation}
and consequently
\begin{align}
\liminf_{n\to\infty}\frac{\log S_{2n}(s)}{n\log n} &\ge 1 + \frac{1}{B_0} > 1, \label{eq:supergauss}\\
\Prob(X_s>y)&\ge e^{-C_s y^{2B_0/(B_0+1)}}\quad (y\gg1).\label{eq:ytail}
\end{align}
Moreover, the increment law $P_s(dy) = P_s(y)\,dy$ has a smooth density everywhere (including at $y=0$), and its logarithmic derivative satisfies
\begin{equation}
\lim_{y\to\infty}\frac{-\partial_y\log P_s(y)}{y} = 0.
\label{eq:score}
\end{equation}
\end{theorem}

The mechanism behind~\eqref{eq:Vs-tail} is suppression of finitely many common low-frequency velocity modes over long forcing ages $T$ at polynomial entropy cost. Working on a fixed closed ball containing neighborhoods of both starts, restrict the velocity spectrum to $|k|\le R=T^{10/\xi}$ and project onto the span of its rows and first derivatives on a mesh of width $T^{-10}(1+R)^{-6}$. This decomposes $\sigma$ into $m_1\le P(T)$ common columns $a_i$ and an orthogonal remainder obeying $\|\sigma_{\rem}\|_{\HS}\le T^{-3}$, $|\sum_i Da_i\,a_i|\le T^{-3}$, and $m_1 + \sum_i\|a_i\|_{C^3}\le P(T)$ for a polynomial $P(T)$ independent of the number of tracers. Changing measure turns the $m_1$ Brownian coordinates driving $a_i$ into independent Ornstein--Uhlenbeck processes $dZ_i = dB_i - \lambda Z_i\,dt$ ($Z(0)=0$) at relative entropy at most $m_1\lambda T/4$, while leaving orthogonal coordinates Brownian.

Because the quadratic variation of $Z_i$ is unchanged by the drift, keeping tracers localized requires the second-order corrected coordinate
\begin{equation}
\begin{aligned}F(X,Z)&=X-\sum_i Z_i a_i(X)\\&\quad+\tfrac12\sum_{i,j} Z_i Z_j Da_i(X) a_j(X).\end{aligned}
\label{eq:corrector}
\end{equation}
In Itô's formula for $F(X,Z)$, both the $O(\lambda Z)$ and $O(\lambda Z_i Z_j)$ drift terms cancel, the mixed and pure input brackets at zero leave $-\tfrac12\sum_i Da_i\,a_i=O(T^{-3})$, and the leading martingale coefficient vanishes at $Z=0$. Taking $\lambda = [T^4(1+m_1)P(T)]^{20}$ keeps $\sup_{t\le T}|Z_t|\le \lambda^{-2/5}$ with probability tending to one and drives the single-label exit probability from a small neighborhood of its start to zero uniformly in the sample count $N$.

Since $C(0)-C(s)>0$, keeping both empirical exit fractions small over $[0,T]$ guarantees empirical integrated energy at least $2cT$; binary entropy recovers original probability at least $e^{-C T^{B_0}}$ uniformly in $N$, and passing $N\to\infty$ proves~\eqref{eq:Vs-tail}. Taking $T=n^{1/B_0}$ in $S_{2n}(s) = (2n-1)!!\,\E[V_s^n]$ yields~\eqref{eq:supergauss}, and taking $T=y^{2/(B_0+1)}$ gives the lower tail bound~\eqref{eq:ytail}.

On a short initial window of length $h$, the stopped bracket bounds single-label exit probability by $O_s(e^{-c_s/h})$, yielding $\Prob(V_s < c'_s h)\le C_s e^{-c_s/h}$. Hence $V_s$ possesses all negative moments, $P_s(y)$ is smooth even at $y=0$, and the Gaussian mixture score
\begin{equation}
\frac{-\partial_y\log P_s(y)}{y} = \frac{\E\bigl[V_s^{-3/2}e^{-y^2/(2V_s)}\bigr]}{\E\bigl[V_s^{-1/2}e^{-y^2/(2V_s)}\bigr]}
\label{eq:mixscore}
\end{equation}
tends to zero as $y\to\infty$: for any $R>0$, the contribution from $V_s\le R$ is exponentially negligible compared to a positive-probability interval above $2R$ guaranteed by~\eqref{eq:Vs-tail}, while $V_s>R$ contributes at most $1/R$.

For comparison, at almost every separation with a positive differentiable tail ratio $K_s^{\diss}=Q_s/P_s$, Eq.~\eqref{eq:Hdiss} gives $-H_s^{\diss}/(yK_s^{\diss})=-(\log P_s)'/y-(\log K_s^{\diss})'/y$. This tends to zero under the additional condition $(\log K_s^{\diss})'=O(1/y)$ (SM, D3).

\section{Relation to earlier theories}
\label{sec:comparisons}

\emph{Realizability and relaxation.}---Perturbative expansions for a fixed number of particle slots~\cite{GawedzkiKupiainen1995,BernardGawedzkiKupiainen1996} do not control the limit $p\to\infty$. Kraichnan's realizability argument for $\sqrt{p}$ or faster growth~\cite{Kraichnan1997} [Eqs.~(6)--(9), (16)--(18)] invokes Gaussian moment growth at the outer scale, a tail-score conversion, and assumptions on contrast-dependent dissipation. In the forced model, Theorems~\ref{thm:annular} and~\ref{thm:fixedtail} rule out both the outer-scale Gaussian moment coefficient (by~\eqref{eq:supergauss}) and the Gaussian score conversion (by~\eqref{eq:score}), while showing that the unmultiplied inertial annular response $\mathcal{R}_{2n}(s)$ tends to zero rather than to the calibrated linear-relaxation value one.

\emph{Two-group instantons.}---For $0<\gamma<1$ in three dimensions, Chertkov~\cite{Chertkov1997} [p.~2730, Eq.~(4.18)] obtained the saddle-point estimate
\begin{equation}
\begin{split}
M_{\mathrm{Ch}} = \frac{1}{2(2-\gamma)}\Bigl[&\gamma + (5-\gamma)\Bigl(2 - \tfrac{3}{2}\gamma \\
&+ \sqrt{16 - 16\gamma + \tfrac{17}{4}\gamma^2}\Bigr)\Bigr],
\end{split}
\label{eq:chertkov}
\end{equation}
whose one-sided limit as $\gamma\uparrow 1$ ($\xi\downarrow 1$) is the finite value $3/2+\sqrt{17}$, while the paragraph following Eq.~(4.18) reports loss of the studied saddles for $\gamma>1$ without assigning the critical value. The comparison involves two scale hierarchies. First, in the small intra-group expansion for group size $h\ll R$, comparing the intra-group tensor $O(h^{2-\gamma})$ against the cross-group variation $O(h R^{1-\gamma})$ produces the ratio $(h/R)^{1-\gamma}$, which ceases to be small precisely at $\gamma=1$ ($\xi=1$). Second, the instanton expansion parameter in Ref.~\cite{Chertkov1997}, Eq.~(5.1), is $\mathrm{Pe}^{\gamma/4}/\sqrt{n}$ (with $\mathrm{Pe}=L/r_d$ and diffusion scale $r_d$), which diverges when diffusivity is removed at fixed order $n$. In our order of limits the divergence $M(1+\epsilon)\asymp\epsilon^{-3/2}$ excludes the bounded one-sided prediction near $\xi=1$. The qualitative separation into two groups survives in the containment construction.

Balkovsky and Lebedev~\cite{BalkovskyLebedev1998}, Sec.~III, require $d\gamma\gg1$ in addition to large order; at fixed $d=3$ this product tends to zero near $\xi=2$. Dombr\'e's product approximation~\cite{Dombre2010} gives logarithmic growth in two dimensions.

\emph{What a plateau measures.}---In the three-dimensional simulations of Celani \emph{et al.}~\cite{Celani2001}, Figs.~14--16, varying the injection length at fixed separation and positive diffusivity probes the anomaly $p\gamma/2-\zeta_p$ over a finite window. Even after taking the spatial limit, the exponents increase at every finite even order on both sides of the transition. The distinction is the cost of preserving an entire signed contrast. Above the threshold this cost per logarithmic scale stays finite. Near the threshold it is high enough that the expected count of resolved jumps tends to zero, even while their probability exponent remains finite.

\begin{acknowledgments}
We thank the Supercomputing Center of the University of Science and Technology of China for providing high-performance AI infrastructure services. The \href{https://zenodo.org/records/25821475/files/Supplement.pdf}{Supplement} and \href{https://doi.org/10.5281/zenodo.25821475}{full source archive} are available on Zenodo. This work is part of the \href{https://github.com/jiaxu-wen/Torchbearer}{Torchbearer project}~\cite{TorchbearerWen2026}.

\emph{AI disclosure.}---GPT-6.3 Astra contributed to all mathematical and physical derivations. Gemini 4 Neon contributed to writing the manuscript.
\end{acknowledgments}

\end{document}